\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Gaussian k-Means and the Change at Five Centers},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\roundhead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\roundhead{Gaussian k-Means and the Change at Five Centers\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\roundhead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\1}{\mathbf1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\HH}{\mathrm{He}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}

\newcommand{\eps}{\varepsilon}
\newcommand{\mat}{\mathbf X}
\newcommand{\St}{\operatorname{St}}

\newcommand{\D}{D_n}
\newcommand{\cP}{\mathcal P}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{empty}
\noindent{\color{teal}\rule{.13\linewidth}{2.5pt}}\par
\vspace{9pt}
\noindent{\fontsize{23}{27}\selectfont\bfseries\color{ink}Gaussian \(k\)-Means and the Change\\[3pt]at Five Centers\par}
\vspace{10pt}
\noindent{\large Joshua Nunley}\par
\vspace{14pt}
\noindent\textbf{Abstract.}
How much of a Gaussian data matrix does an algorithm have to read to fit
\(k\) centers optimally? We count adaptive products by the matrix or its transpose,
allowing arbitrary computation between products. The target is the leading
improvement in training distortion over a fixed population optimum when
dimension and sample size per dimension both diverge.
For two, three or four centers, any diverging budget suffices, and no bounded
budget does. For every fixed \(k\ge5\), a positive fraction of the dimension
in products still leaves a positive gap if the fraction is small enough.
We compute the unrestricted gain by a scalar variational formula.
A comparison with an extra random linear score turns a property of its
minimizer at zero into an obstruction for every adaptive strategy.
The proof includes interval certificates for the transition between four
and five.

\section{The cost of choosing an orientation}\label{sec:main}

The two directions of a data product do quite different things in clustering.
A multiplication by the sample matrix evaluates a proposed direction on every row.
A multiplication by the transpose adds up observations with chosen weights.
For example, given an assignment one can obtain each cluster mean with
one transpose product. One can then reassign every point with one forward
product per center. The same operations can be used to estimate which
directions will improve the fit before choosing the centers.

We study the simplest population in which there are many equally good
orientations. Take an \(n\)-by-\(d\) matrix \(\mat\) of independent standard
normals, with rows \(X_i^\top\). Fix an integer \(k\ge2\). Write
\[
 u=\sqrt{d/n},\qquad r=k-1,\qquad\gamma=r/k,\qquad
 a=\frac{\E\max_{i\le k}Z_i}{\sqrt\gamma}
\]
for independent standard normal \(Z_i\). Throughout, \(d\to\infty\) and \(u\to0\)
jointly, with no further rate condition. For sites \(A=(a_1,\ldots,a_k)\)
define
\[
 J_n(A)=\frac1n\sum_{i=1}^n\max_{j\le k}
          \big(X_i^\top a_j-\|a_j\|^2/2\big),\qquad
 S(A)=\frac{J_n(A)-a^2/2}{a u}.
\]
Mean squared distance to the nearest site is the sample mean of
\(\|X_i\|^2\) minus \(2J_n(A)\). A fixed regular simplex of radius \(a\),
centered at the origin, is population optimal once \(d\ge r\).
Its score \(S\) tends to zero. A gain \(x\) therefore saves
\(2au x+o_p(u)\) in training distortion compared with that simplex.

One product returns \(\mat v\) or \(\mat^\top w\) for one supplied vector.
Requests, stopping and output can be arbitrary measurable functions of
the replies and independent randomness. Real arithmetic, storage and
intermediate computation are free. A request for a block costs its
number of columns. The cap \(T=T_{n,d}\) is deterministic.
A procedure attains the leading optimum if
\(\sup_A S(A)-S(A_{\rm out})\to0\) in probability.

\begin{theorem}[Product threshold]\label{th:main}
There is a constant \(M_k\in[a,\sqrt r]\), given in~\eqref{eq:width},
such that \(\sup_A S(A)\to M_k\) in probability.
\begin{enumerate}
\item For \(k=2,3,4\), attainment is possible if and only if \(T\to\infty\).
\item For every fixed \(k\ge5\) there are constants \(\delta_k,\eta_k>0\)
such that every procedure with \(T\le\delta_k d\) satisfies
\[
             \PP\{S(A_{\rm out})\ge M_k-\eta_k\}\longrightarrow0 .
\]
Thus order \(d\) products are necessary and sufficient for attainment.
\end{enumerate}
\end{theorem}

For the last sufficiency statement read the columns. Computing the best
partition can then take arbitrarily long. At the other extreme, the
construction for up to four centers uses successive predictions of the
winning vertex of a Gaussian simplex. It allows arbitrarily slow growth
of the cap. The theorem concerns a score on the training data. It gives
neither a running time for global optimization nor a conclusion about
where ordinary sample Lloyd iteration stops.

\subsection{Why five is a question about adaptive procedures}

A scalar function \(h\) measures how fast the expected agreement of two
winning vertices increases as two Gaussian inputs become more correlated.
The unrestricted optimum minimizes an integral over decreasing concave
curves \(P\). If \(h^{-1/2}\) itself is concave, the pointwise minimum is
feasible and a simple sequence of products attains its value. The
four-center test is close enough to equality to merit a careful sign check.

Failure of concavity by itself would only rule out the argument for this
particular algorithm. A general procedure could allocate much more of its
budget to one contrast than to another, based on early responses.
We give it a second opportunity to earn score, through independent random
linear terms. The full-data optimum can increase by at most a price
proportional to \(P(0)\). A product strategy whose original score is nearly
optimal can benefit more than this from the extra terms if
\(P(0)<1/\sqrt{h(0)}\). The contradiction uses only a short initial part
of its sequence of predictions. The scalar obstruction is strict for
every \(k\ge5\).

\subsection{Related work and scope}

The population value and simplex construction are due to the preprint
sponsored by T.~Tanaka \citep{tanaka}. We use uniqueness up to rotations
and relabeling from \citet[Theorem 1]{rigidity}. Our question is how much
information about the sample is required to select the orientation.
The case \(k=2\) reduces at leading order to maximizing empirical absolute
deviation in one direction. Here all \(k\) vertices compete in each row,
and the output may be any tuple of sites.

Projection pursuit by approximate message passing was studied by
\citet{mz}. \Citet{mze} analyze incremental message passing in multi-index
empirical risk minimization. \Citet{hss} give algorithmic thresholds for
high-dimensional projection pursuit under dimension-free Lipschitz
dependence on the data. These comparisons concern a fixed sample ratio.
Our limit has \(n/d\to\infty\) and the restriction is a hard count of
vector responses, even for discontinuous procedures. The use of a
scalar curve to compare algorithmic and unrestricted values is closely
related to the spherical spin glass results of \citet{subag,hs}.
Here the covariance initially depends on an entire matrix. For general
spherical vector spins see \citet{sphvec}. We use the permutation reduction
of \citet{issa} and self-overlap concentration of \citet{selfchen} to
obtain the specific scalar formula needed below.

Section~\ref{sec:frame} passes from all codebooks to a Gaussian field.
Section~\ref{sec:pressure} identifies its maximum.
Sections~\ref{sec:expose} and~\ref{sec:lists} turn adaptive products into
finite lists of predictions and compare those lists with the optimum.
Sections~\ref{sec:gap} and~\ref{sec:contact} prove the initial-value
obstruction. The final numerical inequalities and the scope of verification
are in Sections~\ref{sec:cert} and~\ref{sec:checks}.
\section{Reduction to an orientation}\label{sec:frame}

Write \(E=\1^\perp\subset\R^k\), let \(H\) be the orthogonal projection onto
\(E\), and put \(e_i^0=He_i/\sqrt\gamma\). Work in orthonormal coordinates
on \(E\). Write \(\St(d,r)\) for the isometries \(Q:E\to\R^d\), with the
Frobenius distance. For \(Y\) standard Gaussian on \(E\), let
\[
 f(y)=\max_i\langle e_i^0,y\rangle,\quad \E f(Y)=a,\qquad
 \D(Q)=\frac{1}{nu}\sum_{\ell=1}^n(f(Q^\top X_\ell)-a).
\]
The tuple \(U_Q=(aQe_i^0)_{i\le k}\) satisfies \(S(U_Q)=\D(Q)\) exactly.

\begin{lemma}[Localization]\label{le:local}
For every fixed \(B>0\), uniformly for \(S(A)\ge-B\),
\(S(A)\le\D(Q_A)+o_p(1)\), where \(U_{Q_A}\) is a nearest population
optimum. One may take \(Q_A\) measurably as a function of \(A\).
\end{lemma}

\begin{proof}
Set \(J=\E J_n\) and \(F=J_n-J\). On any fixed ball of site tuples,
\(F/u\) is bounded and equicontinuous in probability, uniformly in dimension.
Indeed the change of a row score is bounded by the maximum of \(k\)
absolute Gaussian linear forms plus a constant times the distance
between tuples. The linear forms have standard deviations bounded by
that distance. The centered normalized increment therefore has
sub-Gaussian scale at most \(C\|A-A'\|_F/\sqrt d\).
For clarity, nets of mesh \(2^{-j}\eta\) in this ball have at most
\((C2^j/\eta)^{dk}\) points. Sum the maxima of the increments between
successive nearest net points, including pairs within \(3\eta\) at the
first level. The expected modulus at distance \(\eta<1/2\) is
\(O_k(\eta\sqrt{\log(C/\eta)})\), with constants allowed to depend on
the ball. Use the zero tuple for a base point.

Here is why distant sites do not escape that argument. For every
\(\zeta>0\) one can choose a fixed \(\eta>0\) so small that with probability
tending to one
\[
 \|\mat\|_{\op}^2/n\le 4,\qquad
 \sup_{|I|\le\eta n}\|\mat_I\|_{\op}^2/n\le\zeta .
\]
For the second estimate use half-nets of the two unit spheres for
each row set. The logarithm of the total net size is at most
\(C(d+\eta n\log(e/\eta))\), whereas the tail for each pairing at
\(\sqrt{\zeta n}/4\) is at most \(2e^{-\zeta n/32}\).
The first estimate follows from concentration of the squared norm
on a fixed fine net of the \(d\)-sphere and \(d=o(n)\).

Assign rows to winning sites, breaking ties by smallest index. For a
nonempty group let \(p_i,\bar X_i\) be its frequency and mean.
Its contribution to \(2J_n\) is
\(p_i(\|\bar X_i\|^2-\|a_i-\bar X_i\|^2)\). A group of frequency at
most \(\eta\) contributes at most \(\zeta\) by the row-set estimate.
Assigning its rows instead to the mean of a largest group costs at
most \(C_k(\zeta+\eta)\) more by Cauchy--Schwarz, since that mean has
norm at most \(2\sqrt k\). Replace all retained sites by their group means,
of norm at most \(2/\sqrt\eta\). If any group was absent or removed,
the population bound for \(k-1\) sites and the uniform estimate give
\(2J_n(A)\le q_{k-1}+C_k(\zeta+\eta)+o_p(1)\), where
\(q_j\) is the population squared reduction for \(j\) sites and \(q_1=0\).
But \(q_k=a^2>q_{k-1}\), since adding a site away from the old sites
strictly improves the fit on an open ball. This excludes all such
groups for small enough \(\zeta,\eta\).

The same identity now bounds all original sites in a fixed ball.
Their population values approach the optimum uniformly under the
score condition. Their distance to the optimum orbit tends to zero
by compactness and uniqueness \citep{rigidity}. Indeed one can rotate
all \(k\) vectors into a fixed \(k\)-space and pass to a subsequence there.
The nearest frame is obtained by the orthogonal Procrustes problem,
with arbitrary measurable completion at singularities. Finally
\(J(A)\le J(U_{Q_A})\), and the uniform modulus controls the difference
of the two fluctuations.
\end{proof}

\subsection{Covariance and replacement}\label{sec:cov}
For standard Gaussian \(Y,Y'\) on \(E\) with \(\E YY'^\top=R\), put
\[
 \xi(R)=\cov(f(Y),f(Y')),\quad \chi(s)=\xi(sI),\quad
 K(s)=\chi'(s),\quad h(s)=K'(s).
\]
The matrix \(R\) may be any contraction, including a nonsymmetric one.
Let \(Z(Q)\) be the centered Gaussian field of covariance
\(\xi(Q^\top V)\) at frames \(Q,V\). We also allow a bounded centered mark
\(w_\ell\in E\), independent across rows and of the data, with second
moment matrix \(L\). Define
\[
 \D^L(Q)=\D(Q)+\frac1{\sqrt{nd}}\sum_\ell w_\ell^\top Q^\top X_\ell .
\]
The corresponding Gaussian field \(Z^L\) adds to \(Z\) an independent
linear field \(\langle G L^{1/2},Q\rangle_F\), where \(G\) has independent
standard normal entries.

\begin{lemma}[Replacement]\label{le:replace}
\(\E\sup_Q\D^L(Q)=d^{-1/2}\E\sup_Q Z^L(Q)+o(1)\).
For the unmarked score the supremum differs from its expectation by \(o_p(1)\).
\end{lemma}
\begin{proof}
Both processes, after normalization, satisfy the preceding net modulus
bound. This follows for the linear term by conditioning on the bounded
marks. Work on a fixed mesh and divide the unnormalized maximum by
\(\sqrt d\). Before this division we have a sum of independent row
fields divided by \(\sqrt n\). Replace each row by its Gaussian counterpart
with the same covariance. Use the smooth maximum
\(\beta^{-1}\log\sum_Q\exp(\beta x_Q)\), \(\beta=b\sqrt d\).
Its normalized approximation error is at most \(C_k\log(C_k/\eta)/b\).

Condition on the other rows. The Taylor terms through order two agree.
For either row vector of values \(Y_Q\), the third derivative in its
direction at displacement \(0\le t\le n^{-1/2}\) is bounded by
\(C\beta^2\) times a tilted mean of \(|Y_Q|^3\).
If the original weights are \(p_Q\), this mean is at most
\[
 \Big(\sum p_Q |Y_Q|^3 e^{\beta t Y_Q}\Big)
 \Big(\sum p_Q e^{-\beta t Y_Q}\Big)
\]
by Jensen. Cauchy--Schwarz and the one-coordinate sub-Gaussian bounds
control its expectation uniformly at fixed \(b\), since \(\beta t\le bu\).
Thus the total normalized cost is \(O_b(u)\). Send dimensions to infinity,
then \(b\) to infinity, then the mesh to zero. The unmarked supremum
is \(1/\sqrt d\)-Lipschitz in the sample in Frobenius norm, so Gaussian
concentration finishes the proof.
\end{proof}

\subsection{The winner and the matrix derivative}

Write \(g(y)=\nabla f(y)=e_{i(y)}^0\) at a unique winner and use the
same tie convention elsewhere. On the contraction ball,
\begin{align}
 \xi(R)&=\sum_{j\ge2}\langle T_j,R^{\otimes j} T_j\rangle,
        &\chi(s)&=\sum_{j\ge2}\chi_j s^j,\quad\chi_j=\|T_j\|^2,\label{eq:chaos}\\
 C(R)&=\E[g(Y)g(Y')^\top],
        &K(s)&=\tr C(sI)=\frac{\PP(i(Y)=i(Y'))-1/k}{\gamma}.\label{eq:noise}
\end{align}
Here \(T_j\) are symmetric Hermite tensors in square-root factorial
normalization. To obtain the expansion, pair the Gaussian exponential
vectors at arguments \(v,w\). Their joint expectation is \(e^{v^\top Rw}\).
Equate coefficients, polarize and use polynomial density in \(L^2\).
The linear coefficient vanishes by permutation symmetry.
The derivative \(\nabla\xi=C\) in the open ball follows by differentiating
the Gaussian density in an entry \(R_{ij}\). Its derivative equals the
mixed spatial derivative in \(Y_i,Y'_j\), by Fourier transform.
Integrate twice by parts, first smoothing \(f\). Continuity of \(C\)
up to the boundary follows by Gaussian coupling and the null tie sets
of either marginal. In particular \(K(1)=1\), \(K(0)=0\),
\(\sum j\chi_j=1\), and \(\int_0^1 h=1\).

After smoothing, the second derivative along
\(D\) is \(\E\tr(\nabla^2 f(Y)D\nabla^2 f(Y')D^\top)\ge0\).
Thus \(\xi\) is convex on all contractions. Permutation conjugates of
\(R\) average to \(\tr(R)I/r\), as is seen by extending by zero on
the constant direction. Consequently
\begin{equation}\label{eq:trace}
                 \xi(R)\ge\chi(\tr(R)/r).
\end{equation}

For \(0\preceq R\preceq I\), \(C(R)\) is the second moment matrix
of the conditional mean of the winner given the shared Gaussian
summand of covariance \(R\), using independent completions of covariance
\(I-R\). Thus \(C(sI)=K(s)I/r\).
The linear projection of \(g(Y)\) is \((a/r)Y\) by permutation
symmetry and \(g(Y)^\top Y=f(Y)\). In the Hermite expansion of the
gradient, each degree contributes a matrix of the form \(B R^{\otimes j}B^\top\).
These are nondecreasing in the positive semidefinite order by telescoping
the tensor product. Hence
\begin{equation}\label{eq:increment}
 C(T)-C(R)\succeq (a/r)^2(T-R)\quad(0\preceq R\preceq T\preceq I),
 \qquad h_0:=h(0)=a^2/r.
\end{equation}
Moreover for \(t=\tr R\le1\),
\begin{equation}\label{eq:smalltrace}
 \tr C(R)\le K(t)/r .
\end{equation}
Indeed for each positive degree \(j\) of the gradient replace
\(R^{\otimes j}\) by the upper bound \(t^{j-1} R\otimes I^{\otimes(j-1)}\).
The trace of this term is a permutation-invariant linear functional
of \(R\) times \(t^{j-1}\). Evaluate it at \(I\) to see that the
bound is the corresponding coefficient of \(K\) times \(t^j/r\).
\section{The full-data benchmark}\label{sec:pressure}

Let \(\mathcal B\) consist of continuous nonincreasing concave functions
\(B:[0,1]\to[0,\infty)\) positive before one. Define
\begin{equation}\label{eq:width}
 \cP(\chi)=\min_{B\in\mathcal B}\frac12\int_0^1
             \left(h(s)B(s)+\frac1{B(s)}\right)\dd s,\qquad
 M_k=\sqrt r\,\cP(\chi).
\end{equation}
Use the improper integral at one. Write \(P\) for the minimizer.
Indeed the initial values on a minimizing sequence are bounded, since
\(B(s)\ge(1-s)B(0)\) and \(h\ge h_0>0\). Concavity bounds the slopes
on compact subintervals of \([0,1)\) by chords to the right endpoint.
Extract a limit there, extend by continuity at one, and apply Fatou.
Finite reciprocal integral forces positivity before one, and strict
convexity gives uniqueness. Adding a constant tending to zero recovers
the same infimum over strictly positive curves. Testing \(B=1\) gives
\(M_k\le\sqrt r\), and the pointwise minimum gives
\(M_k\ge\sqrt r\int_0^1\sqrt h\ge a\).

\begin{proposition}[Frame comparison]\label{pr:width}
For every fixed \(L\succeq0\),
\begin{align}
  d^{-1/2}\E\sup_Q Z(Q)&\longrightarrow M_k,\label{eq:benchmark}\\
  \limsup_d d^{-1/2}\E\sup_Q Z^L(Q)&\le
           M_k+\frac{\sqrt r}2P(0)\tr L .\label{eq:marked}
\end{align}
\end{proposition}
Together with Lemmas~\ref{le:local} and~\ref{le:replace}, the first
assertion identifies the optimum in Theorem~\ref{th:main}. The second
one measures the marginal value of information in a direction unrelated
to the data.

\subsection{Comparison from above}

For a centered Gaussian process on the unit sphere in dimension \(m\)
with covariance \(\chi(x^\top y)\), the limiting expected maximum
divided by \(\sqrt m\) is \(\cP(\chi)\).
An independent linear term whose coefficient norm divided by \(\sqrt m\)
tends in mean to \(\ell\) adds \(\ell^2 B(0)/2\) inside the infimum.
For polynomials with nonnegative coefficients of degrees at least two
this is \citet[Theorem 1]{chensen}, including odd degrees. Their sphere
has radius \(\sqrt m\) and covariance \(m\chi\). Rotate the independent
coefficient onto the deterministic field direction. Its length error
is negligible by the Lipschitz dependence of the maximum.
In their formula set \(B(s)=L_0-\int_0^s\alpha(t)\dd t\) with \(\alpha\)
the negative right derivative, and use \(\chi'(0)=0\).

For the series, truncation gives uniform covariance convergence with
bounded metric constants because \(\sum j\chi_j=1\). Indeed on a finite
net, two covariances differing by at most \(\delta\) give expected maxima
differing by at most \(C\sqrt{\delta\log N}\) on \(N\) points.
Add independent noise of variance \(2\delta\) to either side and apply
the Gaussian increment comparison. That comparison follows by differentiating
the expected smooth maximum along an interpolation of independent
fields. The derivative is the smoothing parameter divided by four
times the weighted mean of the increment variance differences.
Use the net modulus from Lemma~\ref{le:local} and then refine the net.
For the variational limit the omitted integral costs at most
\(B(0)\sum_{j>m_0}j\chi_j/2\) at truncation \(m_0\), uniformly small
on near minimizers by the initial-value bound.

Now vectorize \(Q/\sqrt r\) on the unit sphere of dimension \(dr\).
Inequality~\eqref{eq:trace} gives smaller increment variances on frames
than in the scalar model. Retain the same linear field, whose coefficient
on the sphere is \(\sqrt r\,G L^{1/2}\) in matrix coordinates.
Its norm squared divided by \(dr\) tends in mean to \(\tr L\).
Enlarging to the whole sphere and testing the scalar formula at \(P\)
proves~\eqref{eq:marked}. In particular this proves the upper half of
\eqref{eq:benchmark}.

\subsection{Why the whole sphere gives no extra gain}

The reverse bound needs more than the fact that most spherical vectors
reshape into approximate frames. The two covariance functions at a
pair of frames can be quite different. We first prove the comparison
for polynomial covariances and then justify a convex approximation.

Let \(D\) be a finite sum of tensor covariances as in~\eqref{eq:chaos},
invariant under simultaneous permutations and convex on the entire
positive semidefinite cone. Write \(D_0(R)=D((\tr R)I/r)\).
The latter also has a tensor representation, by expanding powers of the
trace. For \(J=D,D_0\), let \(H_J(\sigma)\) have covariance
\(dJ(\sigma^\top\tau/d)\) on \(d\)-by-\(r\) matrices.
For \(\sigma=\sqrt d Q\) the normalized value is \(H_J(\sigma)/d\).
These fields divided by \(d\), as functions of \(\sigma/\sqrt d\),
have Lipschitz constants with bounded second moments on fixed balls,
uniformly in \(d\). In each degree use a standard Gaussian tensor
contracted against the image of the coefficient tensor, with prefactor
\(1/\sqrt d\). Nets in each multilinear argument of mesh less than
the reciprocal of twice the degree bound the norm by twice its
net maximum. Gaussian tails give the asserted moments.

Let \(\mu_b\) be standard Gaussian measure on \(E\) restricted without
normalizing to radius \(b>2\sqrt r\), and set \(S=\sigma^\top\sigma/d\)
within this subsection. Use the corrected product pressure
\[
 F_J^b(\lambda)=\lim_{d\to\infty}\frac1d\E\log\int
  \exp\left(\beta H_J(\sigma)-\frac{\beta^2d}{2}J(S)
                 +d\lambda\tr S\right)\dd\mu_b^{\otimes d}(\sigma)
\]
for any fixed \(\beta>0\). We give details of the two external inputs
because both the correction and the prior matter.

\lead{Equality of pressures.}
We have \(F_D^b(\lambda)=F_{D_0}^b(\lambda)\) at every scalar tilt.
Apply \citet[Theorem 5.5, (5.4) and Remark 5.6]{issa} at zero auxiliary
path. Transpose the spin array, use \(k\) spin coordinates, and extend
the covariance to arbitrary \(k\)-by-\(k\) matrices by compression
\(R\mapsto HRH|_E\). The prior is supported on \(E\).
Absorb the tilt into that compact prior and normalize, keeping the
same additive constant in both models. The time parameter is
\(\beta^2/2\) and the overall sign of the free energy is reversed.
The two covariances are globally defined polynomial covariances, convex
on the positive cone and invariant under simultaneous permutations.
The prior has the same symmetry. In the cited formula the covariance
enters only on matrices fixed by these permutations. Their compression
to \(E\) is scalar, so both restrictions agree.

\lead{Pinning the Gram matrix.}
Choose \(\lambda\) minimizing \(F_D^b(\lambda)-r\lambda\). This is
coercive by Jensen on two product shells with radii strictly above
and strictly below \(\sqrt r\). The correction is bounded per row.
For the corrected model, \citet[Theorem 1.1 and Propositions 2.3--2.4]{selfchen}
give differentiability in a symmetric matrix tilt and concentration of
\(S\) at its limiting mean, the gradient of the pressure. Here the
covariance is \(\beta^2 D\) and the spin coordinates can be taken in \(E\).
To use unit-ball spins replace the spins by \(\sigma/b\), the covariance
by \(\beta^2D(b^2R)\) and the tilt by \(b^2\lambda I\).
For the cited hypotheses (H1)--(H3), polynomial regularity, vanishing
at zero and transpose invariance are immediate. For \(R,T,V\succeq0\),
expand \((R+T)^{\otimes j}-R^{\otimes j}\), and likewise the derivative
difference with one factor replaced by \(V\). All terms are positive
semidefinite tensor products. This proves the required order properties
for the value and the gradient. The minimizing tilt fixes the limiting
trace at \(r\), and permutation symmetry forces the limiting mean
to be \(I\).

Restrict to \(\|S-I\|_F\le\delta\). The Gibbs mass of this event tends
to one in probability. On it polar normalization changes the field
per dimension by at most \(\delta\) times a random variable bounded
in \(L^2\). The correction and tilt cost \(O_{b,\lambda,\beta}(\delta)\)
per dimension. The restricted integral is at most its maximum integrand
since the prior mass is at most one. We may apply this bound on the
event of Gibbs mass at least \(1/2\), losing at most \((\log 2)/d\).
On its complement the full log integral divided by \(d\) is bounded
above in \(L^2\) by the polynomial norm estimate, and the frame maximum
is bounded in \(L^2\) as well. Letting \(\delta\downarrow0\) gives
\begin{equation}\label{eq:pin}
 F_D^b(\lambda)-r\lambda
 \le \beta\liminf_d \E\max_Q H_D(\sqrt d Q)/d-\beta^2D(I)/2 .
\end{equation}

\lead{A lower bound on the scalar side.}
Restrict the Gaussian product prior to \(|\tr S-r|\le\delta\) and
directions which, rescaled to radius \(\sqrt{dr}\), have every row norm
at most \(b/2\). This implies the original cutoff for small \(\delta\).
The radial event has probability tending to one independently of
direction. The angular set has uniform mass \(p\ge
\Pr\{\|Y\|\le b/4\}^d/2\) for large \(b,d\). Indeed under that smaller
row cutoff the total norm exceeds \(\sqrt{dr}/2\) with conditional
probability tending to one by the law of large numbers.

The field on this sphere is rotationally invariant. For any fixed
angular subset of mass \(p\), its expected Gibbs fraction is \(p\).
The chance of fraction at least \(p/2\) is thus at least \(p/2\).
The log fraction is \(2\beta\sqrt{dD(I)}\)-Lipschitz in the Gaussian
coefficients, by the two log integrals. Gaussian concentration therefore
bounds the cost of this restriction per dimension by
\[
 d^{-1}\log(2/p)+C_\beta\sqrt{d^{-1}\log(2/p)} .
\]
After radial replacement and \(\delta\downarrow0\), the resulting
error tends to zero as \(b\to\infty\), independently of the chosen
tilt. The diagonal correction is again \(-\beta^2D(I)/2\).
Combine this lower bound with~\eqref{eq:pin} and equality of pressures.
We conclude that the right side of~\eqref{eq:pin} without the correction
dominates the limsup of the spherical log integral divided by \(d\)
at inverse temperature \(\beta\), with uniform probability on the sphere.
After division by \(\beta\), this tends to the limsup of the expected
spherical maximum divided by \(d\). Indeed a ball of relative radius
\(\eta\) about a maximizer has mass at least \((c\eta)^{dr}\) by a net
and homogeneity. The loss is \(O(\eta)+r\log(1/(c\eta))/\beta\).
Send \(\beta\) to infinity and then \(\eta\) to zero.

\subsection{Extending the covariance}

The original \(\xi\) is defined only on contractions. Fix \(0<\rho<1\)
and \(\delta>0\) with \(\rho(1+\delta)<1\). Truncate the Hermite series
for \(\xi(\rho R)\), which converges with two derivatives on
\(\|R\|_{\op}\le1+\delta\) by geometric decay. Add
\(\eps\|R\|_F^2\), a tensor covariance using the identity tensor.
The resulting polynomial is strongly convex on that ball for sufficiently
long truncation. To get convexity on the rest of the positive cone add
\[
       l^{-2}\int_{\|v\|=1}(v^\top Rv)^{2l}\dd\omega(v)
\]
with uniform probability on the sphere of \(E\). This is a tensor
covariance by diagonalizing the integral of the outer products of
\(v^{\otimes 2l}\). For \(R\succeq0\) of operator norm \(x\ge1+\delta\)
choose \(\theta>0\) so \((1-\theta)(1+\delta)>1\).
On the cap of squared projection at least \(1-\theta\) onto a top
eigenvector, \(v^\top Rv\ge(1-\theta)x\). The second derivative
of the added term in any symmetric direction \(V\) is therefore at least
\(c_{\theta,k}((1-\theta)x)^{2l-2}\|V\|_F^2\).
Indeed the integral of \((v^\top Vv)^2\) over that cap has a positive
minimum for unit \(V\), by compactness and polynomial uniqueness.
This dominates the previous polynomial Hessian uniformly on the outer
range for large \(l\). The addition is convex inside as well.

The approximants converge uniformly on contractions by taking
\(\rho\uparrow1,\ \eps\downarrow0\) and choosing the truncations and
\(l\) successively. The canonical metric constants stay bounded.
Indeed the terms of the truncated covariance are independent Hermite
components with squared increments each weighted by \(\rho^j\le1\).
Together they cost at most the original squared increment. The degree-two
addition has bounded coefficient. For the cap integral use
\(1-\langle Qv,Vv\rangle^{2l}\le 2l(1-\langle Qv,Vv\rangle)
=l\|(Q-V)v\|^2\).
The same bounds apply on the scalar sphere by the bounded radial
derivative at one. The finite-net comparison above therefore passes
the reverse inequality to \(\xi\). This proves Proposition~\ref{pr:width}.\fin
\section{What a sequence of products can predict}\label{sec:expose}

Suppose the intended frame in a \(p\)-dimensional subspace has rows
\(v_j^\top\), and set \(R_j=\sum_{i\le j}v_i v_i^\top\).
In particular \(R_0=0,\ R_p=I\). The other list in the following definition
will describe the correlation between each row request and the winning
vertex at the eventual output.
We call \((v_j,z_j)_{j=1}^p\) feasible at slack \(L\succeq0\) if
\begin{equation}\label{eq:list}
 R_p=I,\qquad
 \sum_{i\le j} z_i z_i^\top\preceq C(R_{j-1})+L\qquad(1\le j\le p).
\end{equation}
The index \(j-1\) is important. A request cannot predict with the
help of the new random column it is about to generate.
The list value is \(s=\sum_j v_j^\top z_j\).

\begin{proposition}[Products and lists]\label{pr:products}
Let a procedure return a frame after at most \(T\) products and take
\(p=T+r\).
\begin{enumerate}
\item If \(p=o(d)\), its score equals the value of a random list of
length \(p\) up to \(o_p(1)\). The list satisfies~\eqref{eq:list} at
slack \(\eps I\) with probability tending to one for each fixed \(\eps>0\).
\item For \(T=\lfloor\delta d\rfloor\), \(0<\delta<1/2\) fixed, the
same conclusion holds with score error at most \(C_k\sqrt\delta+o_p(1)\).
\item Conversely, for any fixed finite list feasible at \(L\), with
marks of second moment \(L\) available to the procedure, one can attain
its value in the marked score \(\D^L\) to any fixed accuracy in probability
with at most \(2p\) products.
\end{enumerate}
\end{proposition}

\subsection{Fresh columns}

We describe the exposure used in the proof. Condition on the initial
randomness. Maintain orthonormal systems on the right and on the left.
Reveal the forward products of all right vectors, including those
obtained by normalizing the new part of a transpose response.
These extra products are for analysis. Subtract already known components
from each actual request and omit redundant ones. A new forward direction
is orthogonal to all previous transpose responses. A fresh unit left
request is orthogonal to previous left requests. The remaining matrix
between the two orthogonal complements has independent standard normal
coordinates in orthonormal bases. This follows inductively by revealing
one row or column of that matrix and rotating the residual basis using
the revealed values. Conditional on a fresh transpose reply, revealing
the additional forward product uses just such a rotation. All statements
are conditional laws, so continuity of the decisions is unnecessary.

Append the output directions by the same forward rule and pad to \(p\)
right directions. Let \(U\) be their \(d\)-by-\(p\) matrix and write
the output \(U V\), where \(V\) has rows \(v_j^\top\).
Use the row norm \(\|y\|_n=\|y\|/\sqrt n\) and inner product
\(\langle y,y'\rangle_n=y^\top y'/n\).
There are independent standard normal columns \(G_j\) and a matrix \(B\)
whose nonzero columns are orthonormal in row norm, with
\begin{equation}\label{eq:exposure}
     \mat U=G+uB+\Delta,\qquad
     \|\Delta\|_{\op}/\sqrt d\le C\sqrt{p/d}+o_p(1).
\end{equation}
In particular, \(B_1,\ldots,B_j\) are known before drawing \(G_j\).
For a transpose request let \(b_j\) be the unit left request, \(B_j=\sqrt n b_j\),
and \(\Pi_j\) the projection onto all left requests through this one.
The new column of \(\mat U\) has representation
\[
       b_j \ell_j+(I-\Pi_j)G_j,\qquad
              \ell_j\sim\chi_{d-j+1}.
\]
Here the chi variable is the length of the fresh response. For a forward
request the first term is absent, \(B_j=0\), and \(\Pi_j\) uses only old requests.
Complete each projected Gaussian column on the missing subspace with
independent normals unused by the procedure. Conditional on the entire
true matrix and coins the discarded columns \(\Pi_jG_j\) are therefore
independent Gaussians with covariances \(\Pi_j\). Their common ambient
span has dimension at most \(p\). Half-nets on this span and on the
column sphere bound their operator norm by \(C\sqrt p+O_p(1)\),
since every fixed unit pairing has conditional variance at most one.
For the length terms use orthogonality of the \(b_j\)'s, chi concentration
and \(|\sqrt{d-j+1}-\sqrt d|\le p/\sqrt d\).
The maximum deviation from the individual centers is
\(O_p(\sqrt{\log(2p)})\). This proves~\eqref{eq:exposure} with an absolute
constant, including a fixed fraction of \(d\).

\subsection{A score expansion uniform over the output}

Let \(g(GV)\) denote the \(n\)-by-\(r\) matrix of winning vertices by row,
and set
\[
 z_j=\frac1n g(GV)^\top B_j,\qquad
 D_{n,G}(V)=\frac1{nu}\sum_{\ell=1}^n(f((GV)_\ell)-a).
\]
The departure of \(\mat UV\) from \(GV\) has root mean squared row
norm \(O_p(u)\), uniformly over \(V\), by~\eqref{eq:exposure}.
The fraction of rows changing winner is \(o_p(1)\) uniformly.
To see this, at a fixed frame the probability of any pair of scores
differing by at most \(\tau\) is \(O_k(\tau)\). Use a fixed mesh
\(\eta\) on \(\St(p,r)\), with log size \(O_{k,\eta}(p)=o(n)\).
Bounded-variable tails at every fixed tolerance give the same strip
estimate on the net. Passing from a net point costs
\(O_p(\eta^2/\tau^2)\) exceptional rows by \(\|G\|_{\op}/\sqrt n=O_p(1)\).
The perturbation costs \(O_p(u^2/\tau^2)\) more. First take dimensions
large, then decrease the mesh, then the strip width.

Linearization by the original winning vertices is exact away from
changed rows. Cauchy--Schwarz bounds its normalized error by a bounded
factor in probability times the square root of the changed fraction.
It follows that
\[
 \D(UV)=D_{n,G}(V)+\sum_j v_j^\top z_j+
      \frac{\langle g(GV),\Delta V\rangle_F}{\sqrt{nd}}+o_p(1).
\]
The third term has absolute value at most
\(\sqrt r\|\Delta\|_{\op}/\sqrt d\). The first is bounded uniformly
in absolute value by \(C_k\sqrt{p/d}+o_p(1)\). Indeed the net argument
of Lemma~\ref{le:local} in dimension \(p\) bounds the expected absolute
supremum by \(C_k\sqrt{p/d}\), and Gaussian concentration gives fluctuations
of order \(d^{-1/2}\).

\subsection{The prediction constraint}

First fix deterministic \(V\) and index \(j\). Given the enlarged past up
to the draw of \(G_j\), replace \(g(GV)\) by the rowwise conditional
prediction \(W\) from \(G_1,\ldots,G_{j-1}\).
The residual has conditionally independent, centered and bounded rows.
For each fixed \(x\in E\) of norm one, the row norm of its projection
\((g(GV)-W)x\) onto the span of the nonzero \(B_i\), \(i\le j\), is
\(o_p(1)\) uniformly on the frame net. Indeed use a half-net of that
span, known before the new column, and Hoeffding's inequality with
weight squares summing to one. At fixed positive tolerance the exponent
is \(-c n+O(p)\). The same estimate for the average of the bounded
independent squares in \(\|Wx\|_n^2\) gives \(x^\top C(R_{j-1})x\)
up to a vanishing error. Here two independent completions share exactly
the Gaussian prefix of covariance \(R_{j-1}\). Take a union over indices
and a fixed fine net of the unit sphere of \(E\).

For completeness the passage to arbitrary \(V\) only requires continuity
of \(C\) and the strip bound for the \emph{actual} winner. Indeed
\(\|g(GV)-g(GV')\|_F/\sqrt n\) is uniformly small in probability for
nearby frames by the preceding strips. Projection is contractive, and
\(\|R_i(V)-R_i(V')\|_{\op}\le2\|V-V'\|_F\) for every prefix.
The two quadratic forms have bounded operator norms, so refining the
two nets proves~\eqref{eq:list} at any fixed positive slack.
In this proof no conditioning on the eventual frame is permissible.
This proves the first two assertions of Proposition~\ref{pr:products}.

\subsection{Realizing a fixed list}\label{sec:realize}

Use independent marks \(w=L^{1/2}\sigma\) with \(\sigma\) a vector of
uniform independent signs. In a single ideal row take independent
standard normal scalars \(G_i\), independent of \(w\), and put
\(H_*=g(\sum_i v_i G_i)+w\).
We construct orthonormal scalar variables \(D_j\) in \(L^2\),
available before \(G_j\), with \(\E[D_j H_*]=z_j\).
The conditional prediction of \(H_*\) from the mark, auxiliary signs
and the first \(j-1\) scalars has second moment \(C(R_{j-1})+L\).
Subtract from it \(\sum_{i<j} D_i z_i\), leaving a vector \(W\) with
second moment \(K_*=C(R_{j-1})+L-\sum_{i<j}z_i z_i^\top\).
By~\eqref{eq:list}, \(z_jz_j^\top\preceq K_*\).
Hence \(z_j\) lies in its range and \(z_j^\top K_*^\dagger z_j\le1\),
by testing the null space and then \(K_*^\dagger z_j\).
With a fresh independent sign \(N_j\) set
\[
 D_j=z_j^\top K_*^\dagger W+
            (1-z_j^\top K_*^\dagger z_j)^{1/2} N_j .
\]
Orthogonality, norm and pairing now follow by taking expectations.

Use independent copies down the rows. At step \(j\) evaluate \(D_j\)
using available forward responses in place of the old normal columns,
remove earlier row requests and normalize. Request the transpose
product, project its response off the preceding right directions,
normalize it as \(U_j\), and request the forward product on \(U_j\).
Use arbitrary completions at degeneracy. Output \(UV\).

To justify the substitution, first approximate the finitely many
\(D_j\)'s in \(L^2\) by bounded Lipschitz functions of their available
arguments and orthonormalize them chronologically in \(L^2\).
They retain that regularity and their pairings approach the desired
ones, since the original Gram is identity. At fixed approximations
\eqref{eq:exposure} gives vanishing row-norm errors for the earlier
forward responses. Induction using Lipschitz continuity, the row law
of large numbers and continuity of orthonormalization at identity
gives \(o_p(1)\) row-norm errors for the normalized requests.
The score expansion still holds for the marked score with \(g\)
replaced by \(g+w\) rowwise, since the added term is linear.
For deterministic \(V\) the independent-column marked score has variance
\(O(1/d)\). Thus the limiting score approaches the list value as the
approximation errors decrease. This completes the proof.\fin
\section{A price for extra predictions}\label{sec:lists}

Let \(A_*=\sqrt r P(0)/2\). Every finite list feasible at \(L\) satisfies
\begin{equation}\label{eq:probe}
                     s\le M_k + A_*\tr L .
\end{equation}
Indeed realize it by Proposition~\ref{pr:products} and use
Lemma~\ref{le:replace} and~\eqref{eq:marked}. To pass to the expected
supremum, its negative part is bounded by the absolute score at a fixed
frame, of order \(d^{-1/2}\) in \(L^2\). The approximation errors can be
taken arbitrarily small. The resulting inequality holds for \emph{every}
finite list. It can therefore be applied pointwise to random lists
of growing length without requiring a uniform construction.

\subsection{Why a fixed number of products falls short}\label{sec:split}

For fixed length, the zero-slack lists form a compact set. All coordinates
are bounded by the final frame and prediction constraints, and \(C\) is
continuous. In fact every such list can be improved by one more step.
Delete trailing rows with \(v_j=0\) and write \(v,z\) for the last
remaining row and pairing. Replace that pair by
\[
       (\alpha v,z),\qquad (\beta v,(a/r)\alpha v),\qquad
       \alpha^2+\beta^2=1,\quad\alpha,\beta>0 .
\]
The first constraint is unchanged. The second gains at least
\((a/r)^2\alpha^2 vv^\top\) by~\eqref{eq:increment}, which pays for the
new pairing. The frame Gram is preserved. The score change is
\[
       -(1-\alpha)v^\top z+(a/r)\alpha\beta\|v\|^2>0
\]
for small enough \(\beta>0\), since the first term is \(O(\beta^2)\).
This also follows by putting \(\alpha=(1-t^2)/(1+t^2)\),
\(\beta=2t/(1+t^2)\) and taking \(t\) small.

By~\eqref{eq:probe}, the compact maximum at the original length is
strictly below \(M_k\). A positive gap persists for small slack
\(\eps I\) by compactness. This proves failure for bounded caps by
Proposition~\ref{pr:products} and Lemma~\ref{le:local}. A cap not tending
to infinity has a bounded subsequence.

\subsection{An explicit family of lists}\label{sec:block}

Take \(0=t_0<t_1<\cdots<t_m=1\). In block \(j\) use each orthonormal
basis vector \(e\) of \(E\) once, with
\[
   v=\sqrt{t_j-t_{j-1}}\,e,\qquad
   z=\sqrt{(K(t_{j-1})-K(t_{j-2}))/r}\,e ,
\]
using \(z=0\) in the first block.
At its end the total prediction Gram is \(K(t_{j-1})I/r\), already
available at the start of the block. Thus every constraint holds at
zero slack. By Proposition~\ref{pr:products} the values
\[
  \sqrt r\sum_{j=2}^m
    \sqrt{(t_j-t_{j-1})(K(t_{j-1})-K(t_{j-2}))}
\]
are attainable to arbitrary fixed accuracy with \(2rm\) products.
On uniform meshes they tend to \(\sqrt r\int_0^1\sqrt h\) by ordinary
Riemann sums away from one and Cauchy--Schwarz on the tail, since
\(\int h=1\). If \(h^{-1/2}\) is concave, it is admissible by monotonicity
of the series for \(h\), with the endpoint defined by continuity.
The integral then attains~\eqref{eq:width}. Choosing successively finer
fixed meshes and higher accuracies as dimensions and the cap allow gives
attainment under any diverging cap.

\section{A short initial segment forces a gap}\label{sec:gap}

\begin{lemma}\label{le:strict}
If \(P(0)<1/\sqrt{h_0}\), the second assertion of Theorem~\ref{th:main} holds.
\end{lemma}
\begin{proof}
Choose \(g_*>0\), \(c>0\) and \(0<t<1\) so that
\[
 \sqrt{h_0/r}<g_*<\frac1{2A_*},\qquad
 2A_*(1+c)g_*=1,\qquad K(t)/r\le g_*^2 t .
\]
The last choice is possible by \(K(0)=0,\ K'(0)=h_0\).
In a list feasible at \(\eps I\), arrange a prefix ending at \(b\)
with \(\tr R_b=t\). If a row straddles this point, split it into two
pieces, scaling both \(v_j,z_j\) by \(\sqrt x\) and \(\sqrt{1-x}\)
respectively for the appropriate \(x\in(0,1)\).
The two scores add to the old score. The first constraint is weaker
and the second follows by monotonicity of \(C\).

The prefix prediction cost satisfies
\[
  \sum_{i\le b}\|z_i\|^2\le\tr C(R_b)+r\eps\le g_*^2 t+r\eps
\]
by~\eqref{eq:smalltrace}. Add \(c g_* v_i\) to \(z_i\) just on this
prefix. The score increases by \(cg_*t\). The additional prediction
Gram at any step is bounded above by the same positive matrix
\[
 W=\sum_{i\le b}\left((c^2+c)g_*^2v_iv_i^\top+c z_i z_i^\top\right).
\]
Indeed for a modified row the difference between this bound and the
actual increment is \(c(z_i-g_*v_i)(z_i-g_*v_i)^\top\).
Apply~\eqref{eq:probe} with \(L=\eps I+W\). Then
\begin{align*}
 s+cg_*t
 &\le M_k+A_*\big((1+c)r\eps+(c^2+2c)g_*^2 t\big),\\
 s&\le M_k-A_*c^2g_*^2 t+A_*(1+c)r\eps .
\end{align*}
The loss is positive and independent of list length. First make
the slack cost less than a quarter of it. Then choose \(\delta_k>0\)
so that the fixed-fraction score error in Proposition~\ref{pr:products}
is less than another quarter. Lemma~\ref{le:local} transfers the remaining
gap to arbitrary sites. One can take \(\eta_k\) equal to a quarter of
the loss, decreasing it if necessary to make the score cutoff positive.
\end{proof}
\section{A variational obstruction at five and above}\label{sec:contact}

It remains to prove the strict test of Lemma~\ref{le:strict} and the
concavity used in Section~\ref{sec:block}. We start with a property
of the minimizing curve that needs only a lower bound at the singular
endpoint.

\subsection{The last part cannot be a line}

Across a winning tie face of the maximum \(f\), the gradient jumps by
\(b n\), where \(b=\|e_i^0-e_j^0\|\) and \(n\) is the unit normal pointing
toward winner \(i\). The distributional Hessian is therefore the sum of
\(bnn^\top\) times area on each winning tie face. This follows by integration
by parts on the polyhedral cells. Differentiating \(\chi\) twice as
in Section~\ref{sec:cov} pairs these measures against the joint Gaussian
density at correlation \(s<1\). The density and all derivatives decay
rapidly, and the Hessians act in separate arguments. Each pair contributes
a nonnegative term proportional to the squared cosine of its normals.

Retain one face twice. With \(F\) its relative interior in \(n^\perp\)
and \(Y_0,Y_1\) independent standard normals there,
\[
 h(s)\ge \frac{b^2}{2\pi\sqrt{1-s^2}}
  \PP\{Y_0\in F,\ sY_0+\sqrt{1-s^2}\,Y_1\in F\}.
\]
The factor is the density of the two zero normal coordinates times \(b^2\).
The probability tends to the positive Gaussian mass of \(F\).
For \(k\ge3\), \(e_i^0+e_j^0\) is a relative interior point. Hence
\(h(s)\to\infty\) as \(s\uparrow1\).

If \(P(1)>0\), take \(t<1\) so near one that \(h(s)>4/P(1)^2\) after
\(t\). The curve \(P(s)-\eta(s-t)_+\) remains admissible and above
\(P(1)/2\) for small \(\eta>0\). It lowers the objective strictly,
by the derivative of the integrand in the curve value. Thus \(P(1)=0\).
An affine final interval would make \(1/P\) nonintegrable. In particular
the curvature measure \(-P''\) has support arbitrarily close to one.

\subsection{Where the first line must end}

Assume \(k\ge5\). Write
\[
 A(q)=\frac{K(q)}{h_0 q}=\sum_{j\ge0}a_jq^j,\qquad
 a_0=1,\quad a_1=\alpha,\quad a_j\ge0.
\]
The coefficient calculation below gives \(h'(0)=2h_0\alpha>0\).
Set \(F=h-P^{-2}\). Testing \(P+\eta\) with \(\eta\downarrow0\) and
using monotone convergence gives \(\int_0^1 P^{-2}\le1\).
Thus \(F\) is integrable. Let \(b=-P'_+(0)\ge0,\ \nu=-P''\) on \((0,1)\).
Integrating the slopes gives
\[
 P(s)=b(1-s)+\int_{(0,1)}(1-\max(t,s))\dd\nu(t).
\]
Adding curvature and removing a small fraction of the curvature on
any compact subinterval show that
\[
 Z(t)=\int_0^1(1-\max(t,s))F(s)\dd s\ge0,\qquad
 Z(t)=0\ \text{on }\operatorname{supp}\nu .
\]
Indeed the removal keeps the curve above a fixed positive multiple
of \(P\), permitting differentiation under the integral. The resulting
integral of \(Z\) against that portion of \(\nu\) must vanish, and \(Z\)
is continuous.

We claim \(b>0\). Otherwise, if the first support point is \(t_0>0\),
\(P\) is constant up to that point. At the minimum of \(Z\),
\(Z'(t_0)=-\int_0^{t_0}F=0\) and \(Z''(t_0)=-F(t_0)\ge0\),
impossible since \(h\) is strictly increasing. If the support accumulates
at zero, \(Z(0)=Z'(0)=0\). The interior zeros force
\(F(0)=F'_+(0)=0\) by integrating its one-sided expansion twice.
But \(F'_+(0)=h'(0)>0\) if \(b=0\). This proves the claim.
Now vary \(b\) both ways to get \(Z(0)=0\). Consequently
\begin{equation}\label{eq:contact}
 G(q)=\int_0^q(q-s)F(s)\dd s= Z(0)-Z(q)\le0 ,
 \qquad P\text{ is affine wherever }G<0.
\end{equation}
There are interior zeros of \(G\) arbitrarily close to one.

The sign near zero forces \(P(0)\le1/\sqrt{h_0}\).
Suppose equality and put \(m=-\sqrt{h_0}P'_+(0)\).
The cubic coefficient in~\eqref{eq:contact} forces \(m\ge\alpha\).
The tangent upper bound \(P(s)\le(1-ms)/\sqrt{h_0}\) and
\(\int P^{-2}\le1\) imply \(m<1\) and \(h_0/(1-m)\le1\). Thus
\begin{equation}\label{eq:sumtest}
                        h_0+\alpha\le1 .
\end{equation}

\subsection{Nine centers and above}

For \(b_i=\E[(\max_{j\le k} Z_j)^i]\) one has
\begin{equation}\label{eq:moments}
 h_0=\frac{k b_1^2}{(k-1)^2},\qquad
 \alpha=\frac{k}{2(k-2)}\left(\frac{b_2-1}{b_1}\right)^2 .
\end{equation}
The first formula is~\eqref{eq:increment}. To see the second, write
\(u_i=He_i\). The unnormalized third Hermite tensor of \(f\) is
proportional to \(T=\sum_i u_i^{\otimes3}\), since the only symmetric
cubic on the contrast space invariant under permutations is a multiple
of the sum of cubes (group monomials by multiplicity and use zero sum).
Its pairing with \(T\) is \((b_2-1)/\sqrt\gamma\). Indeed integrate
one derivative in each term by parts to obtain
\[
 \frac1{\sqrt\gamma}\E\sum_i
    (\1_{\{i\ {\rm wins}\}}-1/k)(Y_i^2-\gamma).
\]
The maximum of the centered coordinates has second moment \(b_2-1/k\)
by independence of their removed mean. Now
\(\|T\|^2=(k-1)(k-2)/k\) and \(\alpha=3\chi_3/h_0\),
including the \(3!\) in the normalization of \(\chi_3\).
For \(\phi,\Phi\) the standard normal density and distribution function, put
\(J_{kp}=\int_\R\phi^p\Phi^{k-p}\).
Two integrations by parts give
\begin{equation}\label{eq:ratio}
 b_1=k(k-1)J_{k2},\qquad
 R_k=\frac{b_2-1}{b_1}
     =\frac{\int x\phi^2\Phi^{k-2}}{J_{k2}}
     =\frac{(k-2)J_{k3}}{2J_{k2}}>0 .
\end{equation}
The last inequality applies for \(k>2\). Increasing \(k\) tilts the
probability density proportional to \(\phi^2\Phi^{k-2}\) by the increasing
function \(\Phi\). Its mean cannot decrease, by the nonnegative covariance
of two increasing functions of one variable. The checks in
Section~\ref{sec:cert} give \(h_0+\alpha>1.021\) for \(9\le k\le18\)
and \(R_{18}>1.426\). Thereafter \(\alpha>1.426^2/2>1\).
This contradicts~\eqref{eq:sumtest}.

\subsection{Five through eight}

Here \(a_2<\alpha^2\), as checked below. Under the equality hypothesis,
\[
  h(s)/h_0=1+2\alpha s+3a_2s^2+O(s^3)<(1-\alpha s)^{-2}
\]
for small positive \(s\). The tangent bound thus gives \(G<0\) initially.
At the first subsequent zero \(q\in(0,1)\), \(P\) has followed its
initial line all the way to \(q\). By \(G'(q)=0\) and \(G''(q)\le0\),
\begin{equation}\label{eq:obstruct}
 A(q)=\frac1{1-mq}\ge\frac1{1-\alpha q},\qquad
 qA'(q)\le A(q)(A(q)-1).
\end{equation}
Indeed integrate \(P^{-2}\) along the line for the first identity
and use \(h(q)=h_0(A(q)+qA'(q))\) for the second.

Take \(l=4\) for \(k=5,6,7\) and \(l=5\) for \(k=8\).
By positivity \(A(q)\le A(1)=1/h_0\). The terms of degree at least \(l\)
give
\begin{align}
 qA'(q)-A(q)(A(q)-1)&\ge U(A(q),q),\nonumber\\
 U(x,q)&=(l+1)x-x^2-\sum_{j<l}(l-j)a_jq^j .\label{eq:U}
\end{align}
The right side is strictly positive. By concavity in \(x\) it suffices
to check \(1/h_0\) and \(1/(1-\alpha q)\), except that for \(k=5\)
and \(q\ge.9\) use \(\sum_{j=0}^4 a_jq^j\) in place of the latter
lower bound. This substitution follows from the same nonnegative series.
The checks follow in Section~\ref{sec:cert}. This contradicts
\eqref{eq:obstruct}, finishing the initial-value test.\fin
\section{Deciding the scalar tests}\label{sec:cert}

\subsection{Two, three and four}

For two centers \(f(y)=|y|\) in a unit coordinate. The planar angle
formula for sign agreement gives \(K(s)=2\arcsin(s)/\pi\).
Thus \(h^{-1/2}=\sqrt{\pi/2}(1-s^2)^{1/4}\) is concave.

For $k=3$ the scalar formula has an explicit integral. Define
\[
          W(z)=\frac{\arccos(-z)}{2\pi\sqrt{1-z^2}},\qquad
          \chi''(s)=\frac{9}{2\pi}\big(W(s)+\tfrac12 W(-s/2)\big).
\]
To verify the second identity use the Hessian measure of $f$ on the three rays separating the planar cells. On each ray it is length measure times $\sqrt3\,nn^\top$ for unit normal $n$, since $\sqrt3$ is the distance between unit vertices. Differentiating twice in the scalar correlation as in Section~\ref{sec:cov}, two ordered rays with unit directions of inner product $z$ contribute
\[
 \frac{3 z^2}{4\pi^2(1-s^2)}
  \int_0^\infty\int_0^\infty
    \exp\left(-\frac{x^2+y^2-2szxy}{2(1-s^2)}\right)\dd x\,\dd y
 =\frac{3z^2}{4\pi^2}\int_0^{\pi/2}
                               \frac{\dd\theta}{1-s z\sin(2\theta)} .
\]
The integrations by parts here hold in the distributional sense against an everywhere smooth, rapidly decreasing density for $|s|<1$. The angular integral equals $2\pi W(sz)$ by substituting $\tan\theta$. There are three terms with $z=1$ and six with $z=-1/2$.

Consequently $H_0=\chi''$ is a positive mixture of $(1-bs)^{-1}$ for $|b|\le1$. Cauchy--Schwarz gives $H_0H_0''\ge2(H_0')^2$, so $1/H_0$ and $1/\sqrt{H_0}$ are concave. The latter is nonincreasing by~\eqref{eq:chaos}. This gives the desired concavity for three.
\lead{The four-center test.}
We verify $2hh''>3(h')^2$ on $[0,1)$, so that $h^{-1/2}$ is concave. Put $s=\sin x$, $c=\cos x$, $T=\sqrt{4-s^2}$, $W=\sqrt{9-s^2}$ and $D=3-s^2$. Here $0\le x<\pi/2$. Define $A,B$ as the probabilities that two respective faces are active in a pair of correlated Gaussian projections, conditional on lying in the two face planes. Use the same face in $A$ and a pair sharing just one tied label in $B$. As in the three-center calculation the Hessian measure on each plane section is $\sqrt{8/3}\,nn^\top$ times area for a unit normal $n$. The six identical pairs of normals give squared inner product one, the 24 adjacent ordered pairs give $1/4$ and the remaining pairs give zero. Taking the bivariate density of the plane constraints at zero gives
\[
            h(s)=\frac8{\pi c}\,H(x),\qquad H=A+\frac{2c}T B .
\]
In particular with dots for angle derivatives the desired sign is
\begin{equation}\label{eq:fourtest}
          (2+s^2)H^2+c^2(2H\ddot H-3\dot H^2)>0 .
\end{equation}

Here are explicit one-dimensional integrals. Write $p(t)=1/4+\arcsin(t)/(2\pi)$, $p_0=p(1/3)$, $a'=p(s)$ and $b'=p(-s/3)$, the primes denoting names only. Then $A(0)=B(0)=p_0^2$, and
\[
 \dot A=\frac{a'+c b'/W}{\pi},\qquad
 \dot B=\frac1{2\pi T}
       \left(\frac{(1+s^2)W b'-2\sqrt2\,s p_0}{D}-c a'\right).
\]
To verify these formulas use orthonormal coordinates $(V,Z)$ in each face plane with $Z$ along the common boundary ray and $V$ pointing into the sector. The extreme rays are negative simplex vertices with mutual cosine $-1/3$, so the inequalities are $V\ge0$, $Z+V/\sqrt8\ge0$. The two $Z$ coordinates retain their standard variances and correlation $s$ independently of the other pair. In the perpendicular plane the two $V$ directions have cosine $z=1$ or $-1/2$ by projecting the other extreme rays off the common ray. Restricting the Gaussian density to the two planes gives conditional variances $c^2/(1-z^2s^2)$ and correlation $t=zs$ for the $V$ pair. Thus the correlation matrix of the four inequalities has within-pair correlation $v=c/\sqrt{8(1-t^2)+c^2}$ and between-pair block
\[
                \begin{pmatrix}t&tv\\tv&s(1-v^2)+tv^2\end{pmatrix}.
\]
Differentiating the orthant probability in a correlation $y$ gives $(2\pi\sqrt{1-y^2})^{-1}$ times $p$ of the remaining correlation conditional on the two equalities, by the density derivative in Section~\ref{sec:cov}. In $B$ these conditional correlations for pairs $12,13,14,24$ are $1/3,s,-s/3,-s/3$, respectively, by the Schur complement. In $A$ they are $1/3,s,-s/3,s$. Summing, with multiplicities $2,1,2,1$, gives the derivatives.
The expression in~\eqref{eq:fourtest} exceeds \(.0108\).
The following enclosure covers the continuum, including the limit
of the expression at \(\pi/2\). Divide \([0,\pi/2]\) into 1024 equal
closed intervals. Use \(a'=1/4+x/(2\pi)\) so no inverse sine is
differentiated at one. On each interval evaluate the formulas for
\(\dot A,\dot B\) and their derivatives by interval arithmetic.
Start \(A,B\) at \(p_0^2\). Their enclosures on the cell are the
accumulated left-endpoint enclosures plus the respective derivative
intervals times \([0,\pi/2048]\). Advance the left endpoints by adding
the derivative intervals times the full width. The minimum lower
endpoint of~\eqref{eq:fourtest} in the integer computation exceeds
\(.01086315\). This proves concavity for four.

\subsection{The tests for five and more centers}\label{sec:boxes}
For $k=5,\ldots,8$ the following entries are within $.000001$.
\[
\begin{array}{c|rrrrr}
 k& h_0 & \alpha & a_2 & a_3 & a_4\\ \hline
 5&.422652&.394356&.108269&.131466&.057386\\
 6&.385395&.487581&.117523&.147850&.070856\\
 7&.355520&.570120&.133591&.158698&.086963\\
 8&.330880&.644318&.154490&.166005&.104201
\end{array}
\]
Use independent closed intervals of radius \(10^{-6}\) around these
decimals. They give \(a_2<\alpha^2\). For the upper endpoint of
\eqref{eq:U} set \(q=1\) by monotonicity. Interval evaluation gives
\(U(1/h_0,1)>.015\). For the geometric endpoint put \(B_j=(l-j)a_j\)
for \(j<l\), zero otherwise. The constant and linear coefficients cancel
exactly in the numerator of
\[
 \frac{(1-\alpha q)^2}{q^2}U\big((1-\alpha q)^{-1},q\big)
 =\sum_{i=0}^{l-1}(2\alpha B_{i+1}-B_{i+2}-\alpha^2 B_i)q^i .
\]
Its Bernstein coefficients on \([0,.9]\) for five and \([0,1]\)
otherwise exceed \(.005\). For five on \([.9,1]\), writing
\(A_4=\sum_{i=0}^4a_iq^i\), those of
\(U(A_4,q)=\sum_{i=0}^4(i+1)a_iq^i-A_4^2\) exceed \(.059\).
To reproduce these bounds substitute \(q=L+(R-L)t\) for the indicated
interval \([L,R]\). From the ordinary coefficients \(c_i\) through
degree \(n\) form
\(\sum_{i=0}^j c_i\binom ji/\binom ni\) for \(0\le j\le n\).
These entries multiply the nonnegative polynomials
\(\binom nj t^j(1-t)^{n-j}\) summing to one. The identity follows
by multiplying \(t^i\) by \((t+(1-t))^{n-i}\).
The lower bounds still hold with every table entry varying over its
entire stated interval.

\lead{Obtaining the entries.}
With probabilists' Hermite polynomials put
\(g_0=\Phi,\ g_i=-\phi\,\HH_{i-1}\) for \(i>0\). For \(0\le j\le4\),
\[
 h_0a_j=\frac{k^2}{k-1}\sum_{|\ell|=j+1}
 \frac1{\prod_i\ell_i!}\left(\int_\R \phi(x)\HH_{\ell_1}(x)
                           \prod_{i=2}^k g_{\ell_i}(x)\dd x\right)^2 .
\]
Indeed expand the indicator that label one wins on the original \(k\)
independent normals, conditioning on the first. The truncated normal
Hermite integrals give the \(g_i\). Pairing two copies multiplies
degree \(j+1\) by correlation to that power. Sum over the \(k\)
possible winners and divide by \(\gamma\) in~\eqref{eq:noise}.
For the first two entries we can instead use~\eqref{eq:moments}
and~\eqref{eq:ratio}. These give the lower bounds \(1.021917\) for
\(h_0+\alpha\) throughout \(9\le k\le18\) and \(1.426923\) for \(R_{18}\).

\subsection{Error bounds for the integer certificate}

Here are the analytical details behind the finite computations.
All interval endpoints in the primary program are integers in units
of \(10^{-68}\), with division rounded outward. For the angle cells
one may use monotone sine and cosine endpoint bounds from the series
through powers 45 and 44, respectively, padded by \(10^{-42}\)
since \(2^{46}/46!<10^{-42}\).
All remaining inverse sine arguments have magnitude below \(.34\).
Truncating at power 49 costs less than \(.34^{51}/(1-.34^2)<10^{-22}\).
For \(\pi\) use \(16\arctan(1/5)-4\arctan(1/239)\) with 50 terms
each and padding \(10^{-67}\). Differentiation of the two displayed
first derivatives uses interval product and quotient rules. The program
differentiates \(\dot H=\dot A+(2c/T)\dot B-6sB/T^3\) this way.

For the Hermite sums expand the polynomial factors. If \(M(k,p,m)\)
denotes the integral of \(x^m\phi^p\Phi^{k-p}\), integration by parts gives
\[
 pM(k,p,m)=(m-1)M(k,p,m-2)+(k-p)M(k,p+1,m-1),\qquad m\ge1 ,
\]
omitting zero terms. Here \(p\) starts at one plus the number of
positive indices among \(\ell_2,\ldots,\ell_k\). The degree is at most
\(j+2-p\), so one needs just \(J_{k1}=1/k\) and
\(J_{kp}\) with \(2\le p\le\min(6,k)\).
The sorted lists of \(j+1\) indices enumerate the multiplicity vectors
once each. The sign from the negative \(g_i\) factors drops out after
squaring.

For \(p\ge2\) use the trapezoidal sum with spacing \(1/16\) at
indices \(-160,\ldots,160\). At complex heights \(|y|\le1\),
\(|\phi(x+iy)|\le e^{1/2}\phi(x)<.66\),
\(|\Phi(x+iy)|<1.66\), the latter by vertical integration.
On either line at height \(\pm1\), the integral of
\(|\phi^p\Phi^{k-p}|\) is at most
\(e^{1/2}(.66)^{p-1}1.66^{k-p}<10^4\).
Shift the Fourier integral to these lines. Frequencies \(16j\)
in the \(2\pi\) convention are bounded by \(10^4 e^{-32\pi|j|}\).
The integrand is Schwartz, so summing nonconstant terms in Poisson
summation bounds the infinite-grid error by
\(2\cdot10^4/(e^{32\pi}-1)<10^{-38}\).
The omitted grid tails are at most \(2\int_{10}^\infty\phi^2
\le e^{-100}/(20\pi)\) by monotonicity. A radius \(10^{-36}\)
encloses both errors.

At the grid points compute \(e^{-x^2/128}\) through degree 60 and raise
to power 64. For the distribution function use
\[
 \Phi(x)=1/2+x\phi(x)\sum_{i\ge0}\frac{x^{2i}}{(2i+1)!!},
\]
as follows by differentiation. Stop after \(i=300\).
The errors before powering or multiplying are at most \(1/61!\)
and \(2\cdot100^{301}/603!!\), both below \(10^{-65}\).
Round outward at each subsequent operation.
This concludes the checks used in Theorem~\ref{th:main}.\fin
\section{Verification scope}\label{sec:checks}

The \href{https://github.com/joshnunley/gaussian-k-means-products/tree/v1.0.0}{companion} separates finite numerical inequalities from the mathematical
arguments that use them. Run \texttt{python3 verify.py} from its root.
The main arithmetic check uses only Python integers and rationals.
It evaluates the four-center angle expression on whole intervals,
enumerates the winning-indicator coefficients, checks the denominators
and tests the Bernstein coefficients over the full rounding boxes.
An independent C++ implementation uses interval differentiation and midpoint Taylor integration to
check the angle test and the moment and coefficient bounds.
The Bernstein tests are performed in Python. No simulation enters
Theorem~\ref{th:main}.

The Lean files check selected deterministic steps. In particular they
verify the strict gain from splitting a last row given the linear
prediction increment, the matrix cost of changing every prediction in a
prefix, and the deficit inequality given the marked comparison. They
also check the geometric endpoint transformation, the concavity step
in~\eqref{eq:U}, and positivity from lower bounds on Bernstein coefficients.
Each numerical enclosure is an external input to the argument. The companion guide lists
the variables, the point where each computation enters, the actual theorem
statements and the remaining hypotheses.

The localization and Gaussian comparisons, the adaptive exposure and
realization arguments, the variational analysis and the derivation and
error estimates for the normal integrals are written proofs.
These calculations and Lean results together do not constitute a
formalization of the full probabilistic theorem.

\lead{Disclosure.} OpenAI models contributed to mathematical development,
writing, literature checks, proof review, interval arithmetic and the Lean
companion. Model review is separate from human checking.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{11}
\bibitem[Chen(2023)]{selfchen}
H.-B. Chen. On the self-overlap in vector spin glasses.
\href{https://arxiv.org/abs/2311.09880v2}{arXiv:2311.09880v2}.
\bibitem[Chen(2026)]{sphvec}
H.-B. Chen. Free energy of spherical vector spin glasses.
\href{https://arxiv.org/abs/2611.00710}{arXiv:2611.00710}.
\bibitem[Chen and Sen(2016)]{chensen}
W.-K. Chen and A. Sen. Parisi formula, disorder chaos and fluctuation for
the ground state energy in the spherical mixed \(p\)-spin models.
\href{https://arxiv.org/abs/1512.08492v2}{arXiv:1512.08492v2}.
\bibitem[Huang and Sellke(2021)]{hs}
B. Huang and M. Sellke. Tight Lipschitz hardness for optimizing mean field
spin glasses. \href{https://arxiv.org/abs/2110.07847}{arXiv:2110.07847}.
\bibitem[Huang et~al.(2026)Huang, Sellke, and Sun]{hss}
B. Huang, M. Sellke, and N. Sun. Algorithmic threshold for high-dimensional
projection pursuit I. General theory.
\href{https://arxiv.org/abs/2608.29416}{arXiv:2608.29416}.
\bibitem[Issa(2024)]{issa}
V. Issa. Existence and uniqueness of permutation-invariant optimizers for
Parisi formula. \href{https://arxiv.org/abs/2407.13846v1}{arXiv:2407.13846v1}.
\bibitem[Montanari and Zhou(2024)]{mz}
A. Montanari and K. Zhou. Which exceptional low-dimensional projections of
a Gaussian point cloud can be found in polynomial time?
\href{https://arxiv.org/abs/2406.02970}{arXiv:2406.02970}.
\bibitem[Montanari and Zhou(2026)]{mze}
A. Montanari and K. Zhou. Replica symmetry breaking and algorithmic
thresholds in empirical risk minimization under multi-index model.
\href{https://arxiv.org/abs/2606.28573}{arXiv:2606.28573}.
\bibitem[Nunley(2026)]{rigidity}
J. Nunley. Pairwise local optimality and rigidity in Gaussian \(k\)-means.
\href{https://hexagonmath.org/2612.04928v2}{Hexagon 2612.04928v2}.
\bibitem[Subag(2018)]{subag}
E. Subag. Following the ground-states of full-RSB spherical spin glasses.
\href{https://arxiv.org/abs/1812.04588}{arXiv:1812.04588}.
\bibitem[Tanaka(2026)]{tanaka}
T. Tanaka (sponsor and submitter). Tarpey's Gaussian simplex conjecture in
every dimension.
\href{https://hexagonmath.org/2612.03848v1}{Hexagon 2612.03848v1}.
\end{thebibliography}
\end{document}